\documentclass{amsart}
\usepackage{amsmath,amssymb,booktabs,microtype,tikz}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\DeclareMathOperator{\sgn}{sgn}
\newcommand{\T}{\mathcal T}
\newcommand{\U}{\mathcal U}

\title[Hamiltonian tetrahedralizations along a facet]{Hamiltonian
tetrahedralizations along a polygonal facet}
\author{Nazeeh Abdul-Hadi}
\date{December 26, 2026}

\begin{document}
\begin{abstract}
We determine how many tetrahedra of a given mesh must be
replaced to make its face-adjacency graph Hamiltonian, for meshes
with several pieces attached along a polygonal facet. The optimum
for a spanning path differs from that for a spanning cycle by a
weighted diameter of a tree. The lower bounds allow arbitrary
vertex tetrahedralizations of the same polytope. The construction
joins prescribed exterior paths by choosing a triangulation of the
polygon after the other passages have been determined. For paired
lateral contacts we classify the failures, including an obstruction
on seven vertices that depends on two exact coplanarities. We also
give a necessary and sufficient turn test at a vertex of degree four
with one nontriangular incident facet, and a simultaneous replacement
theorem for several such vertices on the same facet.
\end{abstract}
\maketitle

\section{Introduction}

Let $P$ be a convex three-polytope. A \emph{mesh} is a covering of
$P$ by positive-volume tetrahedra on its vertices, meeting face to
face. Its \emph{dual} has one node per tetrahedron, or \emph{cell},
and one edge for each common triangular face. A \emph{traversal}
is a Hamiltonian path in the dual. Throughout, the coordinates are
fixed and all subdivisions of boundary polygons by diagonals are
allowed. For an initial mesh $\T$ put
\[
  \lambda_{\rm p}(\T)=
   \min_{\U}\,|\T\setminus\U|,
\]
where $\U$ ranges over meshes of $P$ admitting a traversal.
Define $\lambda_{\rm c}$ in the same way for a Hamiltonian cycle,
and take an empty minimum to be infinite.

Problem~29 of the Open Problems Project~\cite{topp} asks whether
$\lambda_{\rm p}$ is always finite. An obstacle in assembling a
traversal is that the owner of a section triangle, the cell on one
side containing that triangle, need not be a possible endpoint.
Even the two owners together can be too small a region to change
\cite{notes}. We give an exact loss formula when the sections meet
one polygonal facet in a prescribed way. The pieces beyond the
sections can be arbitrarily large.

\subsection{The class of meshes}
Fix a vertex $p$. Project the facets missing $p$, called the
\emph{far surface}, centrally onto a plane strictly separating $p$
from the other vertices. This gives a disk with convex boundary,
the \emph{rim}. We keep the same labels in projection. Write
$uvw$ for the convex hull of the indicated vertices, with the
same convention for other simplices. If $Y$ is a region of the
disk, its cone is the union of the segments from $p$ to the
corresponding far points. A \emph{port} on a side $uv$ is the
triangle $puv$.

Consider a true facet $C$ in the far surface. Its cyclic list of
corners consists of the $m\ge3$ rim vertices of a polygon $H$ and
one additional interior site $x_i$ between $d_i$ and $c_i$ for each
of $k\ge1$ distinguished sides $d_i c_i$ of $H$. List the corners
counterclockwise in the projection, so the order is $d_i,x_i,c_i$.
Every other side of $H$ is a rim side. The part of $P$ outside the
cone on $C$ at the arc $d_i x_i c_i$ is denoted by $L_i$. More
precisely, it is the cone on the closed region between this arc and
the corresponding rim arc. Its two interfaces with the cone on $C$
are $pd_i x_i$ and $px_i c_i$. Figure~\ref{fig:cost} shows the
disposition of the parts.

The given mesh consists of the cones on a triangulation of $H$ and
on the ears $d_i x_i c_i$, together with a mesh of each $L_i$ that
retains both interface triangles. Assign the cost
\[
 \delta_i=
 \begin{cases}
  0 & \text{if the port owners in $L_i$ can be ends of a traversal},\\
  1 & \text{otherwise}.
 \end{cases}
\]
Here the traversal must use the given mesh of $L_i$. A single cell
can serve with both contacts.
We impose the following hypotheses on the pieces of cost one.
\begin{enumerate}
\item The given mesh of $L_i$ has a spanning dual cycle.
\item Write $px_i b_i c_i$ for its owner at $px_i c_i$. The
triangles $x_i b_i c_i$ of the cost-one pieces, attached to $C$ in
projection, form with it a strictly convex polygon, each triangle
an ear. The $b_i$ are off the supporting plane of $C$.
\end{enumerate}
Here and below strict convexity of a polygon means that all its
corners have angle less than $\pi$. The triangles $x_i b_i c_i$
may be internal faces of the given mesh.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.89,every node/.style={font=\small}]
\foreach \j in {0,...,5}{
  \coordinate (v\j) at ({60+60*\j}:1.78);
}
\foreach \j in {0,1,2}{
  \coordinate (x\j) at ({90+120*\j}:2.03);
  \coordinate (r\j) at ({90+120*\j}:2.72);
}
\draw[line width=.6pt] (v0)--(r0)--(v1)--(v2)--(r1)--(v3)--(v4)--(r2)--(v5)--cycle;
\draw (v0)--(x0)--(v1) (v2)--(x1)--(v3) (v4)--(x2)--(v5);
\draw[dashed] (v0)--(v1) (v2)--(v3) (v4)--(v5);
\draw (v0)--(v2)--(v4)--cycle;
\node at (-.08,.08) {$H$};
\node[right] at (v0) {$d_1$};
\node[left] at (v1) {$c_1$};
\node at (0,1.79) {$x_1$};
\node at (0,2.28) {$L_1$};
\begin{scope}[xshift=6.0cm]
\foreach \j in {0,1,2}{
  \coordinate (a\j) at ({90+120*\j}:1.12);
  \coordinate (b\j) at ({90+120*\j}:2.20);
  \draw (0,0)--(a\j)--(b\j);
  \fill (a\j) circle (1.45pt) (b\j) circle (1.45pt);
  \node at ({90+120*\j}:1.12) [shift={({120*\j}:.28)}] {$1$};
  \node at ({90+120*\j}:2.20) [shift={({120*\j}:.28)}] {$2$};
}
\fill (0,0) circle (1.45pt);
\node[right] at (0,0) {$0$};
\end{scope}
\end{tikzpicture}
\caption{Left, a schematic disk with three distinguished sides
(dashed). Right, the associated tree, labeled by weight when
all three costs are one. Here $A=10$ and $W=6$.}
\label{fig:cost}
\end{figure}

Form the tree $T$ of triangles of $H$, adjacent across diagonals,
and attach a leaf $i$ at the triangle on each side $d_i c_i$.
Give triangle nodes of degree one or two weight $1$ and those of
degree three weight $0$. Give leaf $i$ weight $1+\delta_i$.
Let $W$ be the maximum sum of node weights on a leaf-to-leaf path,
including both ends. A leaf can itself be a triangle node.

\begin{theorem}\label{loss}
Under the stated hypotheses, put
\[
                  A=m-2+k+\sum_{i=1}^k\delta_i.
\]
Then
\[
          \lambda_{\rm p}(\T)=A-W,\qquad
          \lambda_{\rm c}(\T)=A .
\]
\end{theorem}

The optimization is over all meshes, with no requirement to keep
any old section. Computing $W$ is elementary once the individual
contact costs are given. We do not assume an efficient test for
these costs on unrestricted pieces. Section~\ref{sec:examples}
gives a rational family with $10k+1$ vertices and a choice of
initial mesh for which the two minima are $3(k-2)$ and $4k-2$.

\subsection{Further results and prior work}
The geometric part of the construction is a problem about joining
paths outside a polygon. We solve it for attachments with a spare
side and any pair of contacts on each removed cell
(Lemma~\ref{lem:reserve}). For lateral contacts we give an exact
classification without the spare-side hypothesis
(Theorem~\ref{thm:tips}). We then treat a different local problem
where even the projected region can be nonconvex. At a degree-four
site incident with one polygon and three triangles, a single
prescription detects feasibility for \emph{all} exterior pairings
(Theorem~\ref{thm:star}). Theorem~\ref{thm:shared} permits
simultaneous replacements around one facet.

Arkin, Held, Mitchell and Skiena~\cite{arkin} studied Hamiltonian
triangulations for rendering. Chin, Ding and Wang~\cite{chin}
gave a polytope for which pulling fails at every vertex.
Escalona, Fabila-Monroy and Urrutia~\cite{esc} gave a smaller
example and a construction using Steiner points. In the present
problem all vertices must be original. For a fixed apex the dual
of a cone can be studied by paths in the opposite surface. The
simple-polytope and two-plane constructions in~\cite{notes} are
examples. The degree-four theorem~\cite{degree} allows arbitrary
facets. Its local four-triangle replacement and its coloring
argument are starting points for Sections~\ref{sec:star}
and~\ref{sec:shared}.

The four-contact theorem~\cite{four} classifies rigidity for two
passages in a convex region admitting a mesh with tree dual. We
use one of its cases for a single attachment. The star
theorem~\cite{stars} concerns triangular sectors and permits
different fillings for different requests. In the insertion
problem~\cite{insertion} the objective is to retain tetrahedra
of a smaller polytope on adding a vertex. Here the vertex set is
unchanged. The question is how much of a given mesh can survive
a change in traversal requirements.

\section{Closing paths at a polygon}\label{sec:polygon}

\subsection{Projection and contacts}
Each ray from $p$ into $P$ has a unique last point, which lies on a
facet missing $p$. Indeed an inequality tight at $p$ cannot supply
a finite upper bound on such a ray. Conversely every point of a
facet missing $p$ is last, by its supporting inequality. Thus the
projection of the far surface is a homeomorphism to the vertex
figure. Its faces are convex polygons with strict corners. The rim
can have straight corners. Its sites are precisely the other
vertices cofacial with $p$. In particular every interior site
retains its original incident edges and facets. The cones of the
faces, triangulated in their own planes, form a mesh.

We use a second description of this projection. With $p$ the
origin, write a point on a ray as $t(X,Y,1)$, $t>0$. Use planar
coordinates $(X,Y)$ and height $1/t$. This projective change takes
segments to segments off $p$ and puts $p$ at vertical infinity.
One can subtract an affine function of $(X,Y)$ to put a chosen far
facet at height zero. The rest of the polytope is then at
nonnegative height. In these coordinates coning from $p$ fills
the vertical rays upwards from the base. Equivalently all
statements involving $p$ can be read in the original bounded
chart.

A \emph{filling} of a region uses only the original vertices and
must retain each specified interface triangle, used or unused.
Changes on the outer surface of $P$ are allowed within a true facet.
A \emph{contact} is a selected interface triangle. The fixed paths
outside the region give a matching of the contacts, represented by
\emph{exterior links}. We want paths partitioning the cells of a
filling, joining the contacts in pairs, such that the new paths
and the exterior links form one circuit. A cell can carry both
ends of a path. The two links on a single pair of labels count
separately. No embedding of the exterior links is required.
Removing a temporary exterior link from a circuit gives a path
with the specified ends.

Call a region \emph{flexible} at its ports if this is possible for
every nonempty even set of contacts among the ports and every
matching on it. The filling may depend on the matching. In particular
the internal pairing is free subject to the single-circuit condition.

\begin{lemma}\label{lem:polygon}
A strictly convex polygon with its sides as ports is flexible for
paths of triangles in a triangulation. The same holds for its cone
from a point off its plane, with the lateral triangles as ports.
\end{lemma}
\begin{proof}
For a single pair, triangulate with a dual path between the marked
sides. At a marked side remove an ear containing that side but
not the other marked side, and use the new chord as the mark.
Either end of the side can be tried, so this works until one
triangle remains.

With several exterior links take two consecutive contacts in
cyclic order belonging to different links. Cut off their two sides
and the intervening inactive arc by a chord. The cut is proper,
since at least two marked sides remain outside. Use the single-pair
construction in the part cut off. This joins the two exterior
links into one. Leave the chord inactive and continue. Coning
the triangles preserves all the required adjacencies.
\end{proof}

\begin{lemma}\label{lem:replace}
Suppose some interfaces between regions are selected. Include
the prescribed exterior links, and represent each region by a
node, with an edge for every selected interface or exterior link.
If this multigraph is connected with positive even degrees and
the regions are flexible at their ports, the paths can be joined
in one circuit.
\end{lemma}
\begin{proof}
Start with an Euler circuit. Delete the visits at one node. The
remaining intervals pair the incidences at that node, even when
some of them are single edges. Flexibility supplies a replacement
giving one circuit. Continue one node at a time. The argument
also works when some nodes have already been replaced by fixed
paths or are to be replaced later.
\end{proof}

\subsection{A polygon with attached triangles}
Let $C$ now denote any strictly convex polygon at height zero,
including a subpolygon cut from a far facet by chords. Attach
triangles $B_i=x_i b_i c_i$ on pairwise endpoint-disjoint sides
$x_i c_i$ of $C$, where the new perimeter runs from $x_i$ through
$b_i$ to $c_i$. Assume the enlarged polygon is strictly convex in
projection and all tips $b_i$ have positive height. There is at
least one tip. Call the other sides of $C$ \emph{free sides}.
The nonempty chain of free sides from $c_i$ to the next $x_j$ is
a \emph{gap}. For one tip there is one gap. We retain all lateral
triangles and all $B_i$, which may themselves be interfaces.

The cone on $C$ together with the tetrahedra $pB_i$ is convex.
In fact the affine function of height on $B_i$ vanishes on the
line $x_i c_i$ and is nonpositive on the other tips and on $C$,
by the cyclic order. The lower surface is therefore the maximum
of zero and these affine functions. This proof also works when
the triangles are internal to the original polytope.

We shall use two operations within a gap. A chain containing one
marked side can be replaced by its chord, with that mark transferred
to the chord. Use the spanning path from the side to the chord in
the part cut off, coned from $p$. A one-side chain is unchanged.
Thus an interval with marks can be compressed to one side per mark
by partitioning it into nonempty chains with one mark each. Also,
two consecutive marks of the gap belonging to different exterior
links can be cut off together with the arc between them. The chord
is inactive and the links are concatenated, as in
Lemma~\ref{lem:polygon}. Neither operation removes an attachment
edge. When used below the remaining polygon has at least three
corners. The removed part retains all its old lateral ports.
The constructions on the two sides of the chord meet along its
cone triangle.

\subsection{Changing the apex}\label{sec:row}
Choose one tip $q$ as a new apex, after any compressions. Cone
from $q$ over all boundary facets of the region missing $q$.
The lateral faces give an \emph{upper row} of cells
\[
                         pquv
\]
in order along the perimeter sides $uv$ other than the two
incident with $q$. The two ends of the row own the two lateral
ports at $q$. Below the row are the cells $qB_i$ for $b_i\ne q$
and a copy of $C$ coned to $q$. We choose the triangulation of
this lower copy \emph{last}.

For $b_i\ne q$ write
\[
          L=pqx_i b_i,\qquad R=pqb_i c_i,\qquad
          Z=qx_i b_i c_i
\]
locally for the cells at the attachment. They are pairwise
adjacent. Their three outer faces are
\[
             px_i b_i,\qquad pb_i c_i,\qquad x_i b_i c_i.
\]
We call these the left, right and base faces, respectively. A
\emph{row connection} on the left or right of the attachment is a
transition to the neighboring gap on that side. The face $qx_i c_i$
of $Z$ on the lower copy is available for a \emph{terminal}.
For each gap side $uv$ the corresponding row cell can likewise
take a terminal on $quv$. At the apex $q=b_j$, the base contact,
if used, is itself a terminal over the side $x_j c_j$. Its left
and right contacts occur at the last and first row cells,
respectively.

Once the upper paths and the exterior links are paths pairing
distinct terminals, use Lemma~\ref{lem:polygon} to close them
through the lower copy. This step requires at least one such path.
The sides at the terminals are all distinct. In particular, the
triangulation of the lower copy is allowed to depend on the
upper paths.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small},scale=.88]
\foreach \j in {0,...,7}{
 \coordinate (c\j) at ({-112.5+45*\j}:1.72);
}
\draw (c0)--(c1)--(c2)--(c3)--(c4)--(c5)--(c6)--(c7)--cycle;
\draw (c0)--(0,-2.02) node[below] {$q$} --(c1)
      (c4)--(0,2.02) node[above] {$b$} --(c5);
\node[right] at (c4) {$x$};
\node[left] at (c5) {$c$};
\node at (0,0) {$C$};
\begin{scope}[shift={(5.8,0)}]
\foreach \i in {0,...,7}{
  \coordinate (u\i) at ({.83*\i-2.905},1);
  \fill (u\i) circle (1.55pt);
}
\draw (u0)--(u7);
\draw (u3)--(0,0) node[left] {$Z$} --(u4);
\fill (0,0) circle (1.55pt);
\node[above] at (u3) {$L$};
\node[above] at (u4) {$R$};
\draw (u0)--++(-.55,0) (u7)--++(.55,0);
\draw (-2.9,-1.85) rectangle (2.9,-1);
\node at (0,-1.425) {$q*C$};
\draw[dashed] (0,0)--(0,-1);
\foreach \j in {0,1,2,5,6,7}
  \draw[dashed] (u\j)--({.83*\j-2.905},-1);
\end{scope}
\end{tikzpicture}
\caption{Two attachments and the dual adjacencies after pulling
from $q$. The dashed edges indicate possible terminals. The lower
copy is still to be triangulated.}
\label{fig:row}
\end{figure}

\begin{lemma}[An unused side at each attachment]\label{lem:reserve}
At each attachment use any two of its left, right and base faces
and pair them by an exterior link. Mark an even number of free
sides and pair their ports arbitrarily. Suppose the last side of
each gap is unmarked. There is a filling giving one circuit through
all cells and all exterior links.
\end{lemma}
\begin{proof}
With one tip and just the two lateral contacts, the case of no
free marks will be used several times. Write the gap as
$v_0=c,\ldots,v_m=d,x$, where the tip $q$ is attached along $xc$.
Use a fan of $C$ from $x$. There are two rows of $m$ cells
\[
       pqv_{i-1}v_i,\quad qxv_{i-1}v_i\qquad(1\le i\le m),
\]
and a last cell $pqdx$ adjacent to both cells of the last column.
Start at the first upper cell, visit both cells in each column,
advance along the current row to the next column, and end in the
last cell. The exterior link closes the path.

For the other cases we give the precise choices of row connections.
Use $L,R,Z$ as labels for the three available faces at each tip,
in the order above. For a nonapex tip a pair $L,R$ can use just
the left connection, by following the exterior link from $L$ to
$R$, then going to $Z$ and the lower copy. The reflected choice
works as well. For the pair $R,Z$ one can enter on the left, go
from $L$ to $R$ in the row, and follow the exterior link to $Z$
and then the terminal. With either pair involving $Z$ one can
instead use both row connections and no terminal. Follow the path
$L,Z,R$, taking the exterior link at the specified step.

With at least two tips make these choices, starting the row just
after $q$.
\begin{enumerate}
\item If some tip has pair $L,Z$, take one such tip as $q$.
Every other tip of this type takes both row connections. All
remaining tips take just the left connection.
\item Otherwise, if some tip has pair $L,R$, take such a tip
as $q$. Every other tip takes just the left connection.
\item Otherwise all pairs are $R,Z$. Choose any $q$. The last
nonapex tip takes both row connections and the earlier ones take
just the left connection.
\end{enumerate}
Every gap now requires a connection at one or both ends, counting
a lateral contact at $q$ as a connection. In the first two cases
each gap has one at the right. In the third case the last gap has
one only at the left, and the first gap has both. With one tip use
the connections specified at $q$ itself.

Traverse each unmarked gap in full. With two required connections
this joins them. With one it gives a terminal at the other end.
For a gap with marks and a required connection at the right, keep
its last inactive side alone for that connection and a terminal.
Compress the remaining sides of the gap to one side per mark,
including the whole gap in the compression if there is no
connection at the right. When the left connection is required,
let the first mark take it. Every other mark takes a terminal.

Before using the exterior links on the free sides, each free mark
leads to a terminal. For a mark taking a left connection trace
backwards along the row. One can cross successive tips using both
connections and gaps with no marks. A marked gap entered from the
right stops the path at its reserved terminal. A one-connection
tip or gap likewise ends the path at a terminal. If $q$ is reached,
the base contact there supplies a terminal in cases (1) and (3).
In case (2) the last gap has just a right connection, which always
leads to a terminal. With one tip either its base contact supplies
a terminal or the last inactive side of the marked gap does so.
There is no circuit confined to the row, since it would have to
close at $q$. Thus after using the prescribed links we have paths
at the terminals, and the lower copy closes them as required.
\end{proof}

\section{How many cells must be replaced?}\label{sec:cost}

We prove Theorem~\ref{loss}. A \emph{full section} is a triangle
on vertices of $P$ equal to the intersection of $P$ with a plane
cutting its interior.

\begin{lemma}\label{lem:section}
Each edge of $T$ represents a full section. If a new mesh contains
such a triangle, its dual edge separates the two sides. Every
traversal in this mesh has its two ends on opposite sides, and
the mesh admits no spanning dual cycle.
\end{lemma}
\begin{proof}
The triangle in question is $pyz$ for an internal diagonal $yz$
of the triangulation of $H$ or a distinguished side of $H$.
Both $y$ and $z$ lie on the rim and the open segment $yz$ is
inside the projected disk. For a diagonal, the latter follows
from strict convexity of $H$. For a distinguished side the
additional corner $x_i$ lies beyond it. The section plane thus
cuts the interior. The sides $py,pz,yz$ are all on the boundary
of $P$. Supporting planes along them give, in the section plane,
the three halfplanes defining the triangle. This proves fullness.
There is no further vertex in its plane by extremality.

If the triangle is a face of the new mesh, no cell can have
vertices strictly on both sides. Indeed the open segment of an
edge between those sides would meet the triangle, contrary to
the common-face condition. There is one owner on each side of
the triangle. An adjacency between the sides must use three
vertices in its plane and hence this very triangle. It follows
that the edge is a bridge and must separate the ends of any
traversal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{loss}]
The old sections split $P$ into the cells over the triangles of
$H$ and the pieces consisting of $L_i$ together with their ear
cells $pd_i x_i c_i$. These are precisely the nodes of $T$.
We count a possible saving of one cell for each retained triangle
cell and each retained ear cell. In addition we count a saving
of one at a cost-one index if \emph{all} its $L_i$ cells are
retained. The number of losses is at least $A$ less these savings.

Choose a point inside each end cell of a new traversal, off all the
old section planes. By Lemma~\ref{lem:section}, every retained
section lies on the path in $T$ between the nodes containing these
points. No condition has been put on the sections that have
disappeared. Retaining a cell over a triangle of $H$ preserves all
its incident sections. Thus its node lies on the path and has
degree at most two. Retaining an ear preserves the section of its
leaf. Finally, suppose all cells of a cost-one $L_i$ are retained.
Unless there is an endpoint in $L_i$, the traversal must enter and
leave it by the only two interfaces, giving the forbidden spanning
passage in the given mesh of $L_i$. Thus this saving also occurs
at an endpoint of the tree path. Extend the path to two leaves,
or take any such path through the node if the two points are in
the same piece. The savings are bounded by its weight. For a
spanning cycle every section must disappear and the argument
for $L_i$ again forbids keeping all of a cost-one piece. This
proves both lower bounds.

For a cycle, remove the cone cells over $H$ and the ears.
Retain each cost-zero piece as one exterior path, marking the
two sides $d_i x_i,x_i c_i$ of $C$. For a cost-one piece remove
the cell $px_i b_i c_i$ from its cycle. This supplies a path
pairing two faces at the attachment $x_i b_i c_i$. The side
$d_i x_i$ remains unmarked. Thus the gap before every attachment
ends in an unmarked side. Lemma~\ref{lem:reserve} closes the
circuit. If there are no attachments, $k\ge1$ supplies at least
one pair and Lemma~\ref{lem:polygon} suffices. We have lost at
most $A$ cells.

For a path choose a leaf-to-leaf path of weight $W$. Keep its
triangle cells of degree one or two, a triangular leaf supplying
one free end. At an end leaf $i$ keep the whole piece. Starting
at its section, traverse the ear cell and then $L_i$, with the
last end free. For cost zero use its given passage, and for cost
one open its cycle at a port owner.

At a degree-three node on the path, take its triangle together
with the entire branch on the side off the path. The portion
of $C$ here is a convex subpolygon. It is cut out by the two
path sides of the triangle, with the ears of exactly the leaves
in the branch included. For pieces $L_i$ in this branch make
the same choices as for the cycle. Also put a temporary exterior
link between the two path sides. The enlarged projection is
still strictly convex, since this just cuts off chains of a
strictly convex polygon by chords. All attachments retain their
neighbors and the sides $d_i x_i$ are still unmarked. As before
we can close the paths through the subpolygon, even if the
temporary link is the only one. Remove that link. The result is
a spanning passage between the two path sides through this
entire part.

These changes have disjoint interiors and agree on all the
remaining interfaces. In particular, a base face of a removed
cell shared with a retained cell of $L_i$ is a whole triangle
in the new mesh. Concatenating the passages along the path
saves at least its weight against $A$. This proves equality.
\end{proof}

\section{An exact test for paired lateral contacts}\label{sec:tips}

We return to the attachments of Section~\ref{sec:polygon}.
Here the two lateral ports at each tip are paired together
externally. The base triangle is retained and carries no contact.

\begin{theorem}\label{thm:tips}
Let there be $k\ge1$ tips and mark any even set of free sides,
with any exterior matching on them. A filling giving a single
circuit exists except in exactly the following cases.
\begin{enumerate}
\item There is one tip, and the only marked free sides are
the first and last sides of its gap.
\item There are two tips, both gaps consist of a single marked
side, and in space the line through the two tips is coplanar
with each of these two sides.
\end{enumerate}
\end{theorem}

The first exception is case (III) of the four-contact classification
in~\cite{four}. We give direct proofs of both exclusions.

\subsection{The two exclusions}
Sectioning a filling close to $p$ gives the \emph{link at $p$},
a triangulation of the projected polygon. All its vertices lie
on the perimeter, since all vertices of the region except $p$
project there. This uses extremality, which excludes any other
vertex of $P$ inside the region. Each link triangle gives a cell
containing $p$.

With just one tip $b$ the ear at $b$ would close its own exterior
link, so it is forbidden. The first and last link triangles in
the fan at $b$ are therefore distinct. The first has a contact at $b$. On the side opposite $b$ it either
owns the first free mark directly or borders a pocket in the
link containing that mark. All the cells from this pocket have
their faces opposite $p$ in the supporting plane of $C$. Thus
the pocket has only its first mark and its adjacency to the first
fan cell for entering and leaving. The mark must be passed to
that cell. The last free mark is similarly passed to the last
fan cell. The two exterior pairs now close a circuit. It misses
the cell on the base triangle of the attachment, since that cell
cannot contain $p$ without giving the forbidden ear.

For the second exception write the projected hexagon in order
$s,b,t,u,q,v$ with tips $b,q$. Every lateral port is marked. At
an ear of the link the two contacts use up the cell. Neither
$b$ nor $q$ can be an ear, since its own return would close.
The ears $s$ and $t$ together would close a circuit through the
return at $b$ and the return between $tu$ and $vs$. Similarly
$u,v$ cannot both be ears. A triangulated hexagon has at least
two ears and none are consecutive. The only possibility is a
pair of opposite ears, say $t$ and $v$ after reflection.

The face $btu$ of $pbtu$ is internal. Indeed the plane of
$btuq$ has $p$ on one side and $s,v$ on the other. In height
coordinates it is zero on $tu$ and positive at $b$, so its
height is positive at $s,v$. The fourth vertex across $btu$
cannot be $q$ by coplanarity. It cannot be $v$, since $bv$
would cross the edge $qs$ of the other ear in the convex
planar quadrangle $bqvs$. Thus the cell across $btu$ is $sbtu$.
Its faces $sbt,stu$ are on the boundary, and $pbtu$ has already
used both its contacts. Only one possible transition remains
for $sbtu$, which is impossible.

\subsection{Gaps with room for a terminal}
With one tip and an inactive end of the gap, orient towards
that end and apply Lemma~\ref{lem:reserve}. If both ends are
marked and there are at least four marks, examine the last two.
If they are on different exterior links, cut them off together,
making the last side inactive. Otherwise compress to one side
per mark. The first and last cells each carry an end at $q=b$
and one free mark. Every intermediate cell $pquv$ uses the mark
at $puv$ and the terminal at $quv$. The last free mark leads
to the penultimate one and hence to a terminal. Thus no circuit
closes before filling the lower copy.

Let $k\ge2$. Choose an apex tip $q$ and use the right connection
at every other tip. Each gap except the last receives one
connection at the left. If such a gap has no mark, traverse it
in full to a terminal. Otherwise compress to one side per mark,
use the first mark with the incoming connection and take terminals
at the remaining marks. The last gap also has the right incidence
from $q$.

If any gap has an inactive end, choose it last with that end
by $q$. When the gap is unmarked, traverse it from one end to
the other. This leads from $q$ through the preceding attachment
to a terminal. Otherwise keep the last inactive side alone for
$q$ and a terminal, and handle the rest just as for the earlier
gaps. In both cases one end of $q$ reaches a terminal. Every
other tip leads to a terminal and the only way a free mark can
avoid one before using its exterior link is to lead directly to
$q$. Thus there is no premature circuit.

Now suppose all end sides are marked but a gap has two or more
marks. Place it last. If its last two marks have different partners
outside the pair, cut them off together and use the preceding
case. Otherwise compress to one side per mark, using the two
end cells with their prescribed connections and marks, and
sending the intermediate cells to terminals. The end at $q$
reaches the penultimate mark, which leads to a terminal directly
or through the preceding tip. In all cases the lower copy closes
the paths by Lemma~\ref{lem:polygon}.

\subsection{A change at a single marked side}
It remains that every gap consists of one marked side. Thus $k$
is even. For a gap $xy$ immediately after a tip $b$ let $D$ be
an affine function on the projection vanishing on $xy$ and
positive in the interior. We can use another tip $q$ as apex
and make the following change if
\begin{equation}\label{eq:ratio}
                   \frac{h_b}{D(b)}>\frac{h_q}{D(q)} ,
\end{equation}
where $h$ denotes height. In projection $by$ crosses $qx$
properly. At the crossing the interpolated height on $by$ is
strictly greater, by multiplying~\eqref{eq:ratio} by the value
of $D$ there. Hence $by$ crosses the relative interior of
$p q x$ in space. Replace $pqbx,pqxy$ by
\[
                    I=pbxy,\qquad J=pqby,\qquad K=qbxy .
\]
These are the three cells of the convex bipyramid about its
other diagonal. The construction can also be reflected.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.86,every node/.style={font=\small}]
\foreach \i/\a in {0/0,1/5.9}{
\begin{scope}[shift={(\a,0)}]
\coordinate (q) at (-2,.15);
\coordinate (b) at (-.45,-1.3);
\coordinate (x) at (1.6,-.85);
\coordinate (y) at (2.05,.95);
\draw (q) node[left] {$q$}--(b) node[below] {$b$}--(x) node[below] {$x$}--(y) node[right] {$y$}--cycle;
\ifnum\i=0
  \draw (q)--(x);
  \draw[dashed] (b)--(y);
\else
  \draw[very thick] (b)--(y);
  \node at (0,.01) {$J$};
  \node at (1.05,-.65) {$I$};
\fi
\end{scope}
}
\end{tikzpicture}
\caption{The exchange in projection. The new upper diagonal is
$by$. Cell $K$ lies below the two new upper cells.}
\label{fig:flip}
\end{figure}

Use the two marks $bx,xy$ at $I$. The other row cell at $b$
receives the return from $I$ and goes through $Z$ at $b$ to the
lower copy. Use $J,K$ consecutively, sending $K$ to a terminal
over $xy$. The other incidence of $J$ is the left connection of
the next tip, or the end contact of $q$ if $q$ is next. At all
tips of the row before $b$ take right connections, and after
the changed gap take left connections. Each unchanged gap takes
one connection and its mark.

If $q$ borders the changed gap, its end there already reaches
a terminal via $J,K$. Otherwise it leads to the two neighboring
gap marks. In the latter case it suffices that these are not
paired to each other. Indeed every other gap mark leads to a
terminal, including the one at $I$ through the return at $b$.
The paths can then be closed on the lower copy.

\subsection{Finding the change}
If the ratios at the two tips bordering any gap differ, use
these tips with the larger ratio at $b$. Suppose instead that
every gap $i$ between $b_i$ and $b_{i+1}$ admits an affine
function $H_i$ vanishing on the gap line and giving the correct
heights at both tips. For $k=2$ this is exactly the second
exception.

For $k\ge4$ call a tip \emph{available} if its two neighboring
gap marks are not paired to each other. No two consecutive tips
are unavailable, since the common gap would have two partners.
There are available tips $b_i,b_{i+2}$. Indeed, if any tip is
unavailable take its two neighbors. Compare $H_i$ and $H_{i+1}$.
Their difference vanishes at $b_{i+1}$ and is strictly negative
on gap $i$ and strictly positive on gap $i+1$. If neither
$b_i$ nor $b_{i+2}$ works as $q$ for the change at the other
gap with $b=b_{i+1}$, the difference is nonnegative at $b_i$
and nonpositive at $b_{i+2}$. Its zero line would meet the
strictly convex boundary at three distinct points, one from
$b_i$ to the start of gap $i$, one at $b_{i+1}$, and one from
the end of gap $i+1$ to $b_{i+2}$. This is impossible. We have
proved Theorem~\ref{thm:tips}.\qed

\section{A test at four incident facets}\label{sec:star}

Fix an interior site $x$ of the projected disk of true facets,
of degree four in the polytope graph. Let $a,b,c,d$ be its
neighbors in counterclockwise order. Denote the incident polygons
in order by
\[
        A=xa\ldots b,\quad B=xb\ldots c,\quad
        C=xc\ldots d,\quad D=xd\ldots a.
\]
We permit truncations by diagonals in the facets as long as each
of these polygons retains $x$ and its two neighbors there.
The polygons form a disk, since distinct incident facets intersect
only at $x$ or along their common edge there. Our region is the
union of their cones from $p$. Retain every port on its outer
perimeter. The base polygons may be retriangulated in their
own planes.

For $i=a,b,c,d$, in that order, let $j,k$ be the preceding
and following neighbors and put
\[
          S_i=\sgn\det(j-x,k-x)
\]
in projection. Thus $S_i>0$ when the two sectors on either side
of $xi$ have total angle less than $\pi$ at $x$. We have
$S_a=-S_c$ and $S_b=-S_d$.

For an opposite pair of sectors, say $B,D$, clip them to the
triangles $xbc,xda$. In this smaller region let $Q$ be the
outer polygon, in order $a\ldots b c\ldots d$. Write $T_i$ for
the sign of the turn at $i$ on $Q$, positive at a strictly convex
corner. This turn uses the actual neighbors on $Q$, including
intermediate vertices of $A,C$.

\begin{theorem}\label{thm:star}
If $A,B,D$ are triangles and $C$ has at least four corners,
the following are equivalent.
\begin{enumerate}
\item The region is flexible.
\item Some filling has a traversal between $pbc$ and $pda$.
\item With $Q$ the full outer polygon, at least one line of
the following test holds.
\begin{equation}\label{eq:turn}
\begin{aligned}
 &S_a>0  &&\text{and } T_a>0,\\
 &S_b>0  &&\text{and } T_b>0,\\
 &S_c\ge0&&\text{and } T_c>0,\\
 &S_d\ge0&&\text{and } T_d>0.
\end{aligned}
\end{equation}
\end{enumerate}
\end{theorem}

We first prove a sufficient test which applies to four polygons.
For \emph{each} choice of opposite pair, using its own clipped
polygon $Q$, ask for either of the following.
\begin{enumerate}
\item[(i)] Some $i$ has $S_i>0$ and $T_i>0$.
\item[(ii)] At two opposite spokes $S_i=0$, and at each
of them either $T_i>0$ or the adjacent sector of the pair
\emph{left unclipped} is triangular.
\end{enumerate}

\begin{proposition}\label{prop:clip}
If both choices pass, the four-sector region is flexible.
\end{proposition}
\begin{proof}
First treat the four sectors as separate flexible polygons. Their
possible internal links form a four-cycle. Include the given
exterior links and choose internal links to obtain a connected
even multigraph, when possible. If all sectors have even numbers
of contacts, take the whole cycle. For two adjacent odd sectors
take the long path between them. When all four are odd, the
exterior graph on the sectors is connected or has two components
of two sectors each, by parity. In either case one of the two
opposite pairs of internal links works.

For opposite odd sectors $B,D$ take the path through $A$ if
$C$ has any exterior link to another sector, and similarly with
$A,C$ interchanged. All these cases follow by
Lemma~\ref{lem:replace}. We are left with contacts of $A$ paired
within $A$ and contacts of $C$ paired within $C$. Some link
joins $B$ to $D$ since both counts are odd.

Clip $B,D$ as in the test. In each cap removed mark also the
new chord. Add a temporary link between the two chords. The
graph on the two caps is connected and even, so we can close
one circuit through them. For a triangular sector its unique
outer mark already gives the chord contact and there is no cap.
The same argument treats that position as a node of degree two
without a cell. Deleting the temporary link leaves an exterior
path from $pbc$ to $pda$. We must join these ports in the
clipped region while incorporating any prescribed returns on
$A,C$.

\smallskip
\noindent\emph{A strict turn.}
Suppose $S_c,T_c>0$, the other choices following by symmetry.
The projected union $B\cup C$ is strictly convex. It has the
form of Lemma~\ref{lem:reserve} with tip $b$ attached on $xc$.
Temporarily pair $pbc$ with $pxb$. The side $dx$ is inactive
in this operation. The lemma gives a traversal from $pbc$ to
$pxb$ including all returns on $C$. Follow it by a traversal of
$A$ from $pxb$ to $pxa$ including its own returns, available by
Lemma~\ref{lem:polygon} with a temporary link. Finish with the
cell on $D$.

\smallskip
\noindent\emph{An exact alignment.}
Suppose the zero signs are at $xc,xa$. The projected $x$ lies
strictly between $b$ and $d$. In space $bd$ meets $px$ in both
relative interiors, by the last-point description of projection
and extremality of $x$. Thus $pbxd$ is a plane quadrangle. Switch
its diagonal from $px$ to $bd$ on both sides. We describe the
passage from $pbc$ to $xbd$ on the $B,C$ side.

If $C$ is triangular, the two cells form a pyramid with apex $c$
over this quadrangle. After the switch use $pbcd,xbcd$ in that
order, irrespective of $T_c$. Otherwise the projection of $B,C$
together is convex with the one straight corner $x$. In the
pyramid decomposition from $b$, use the newly prescribed diagonal
$bd$. Write the outer chain of $C$ as $c=v_0,\ldots,v_m=d$.
The upper row consists of $pbv_{i-1}v_i$ for $1\le i\le m$.
There is no cell $pbdx$. The contact $xbd$ is now on the lower
copy, at its side $xd$.

If there are no returns, traverse the upper row from the first
cell to the last. Then traverse the lower fan from $d$ coned to
$b$, starting on $v_{m-1}d$ and ending at $bxcd$. With returns,
compress the chain to one side per mark. Put a temporary link
from $pbc$ to $xbd$. Use the first upper cell with that link
and the first mark. Each other upper cell takes its mark and
a terminal. The other end of the temporary link is the terminal
at $xd$. These paths give a matching on distinct lower sides.
Now choose the lower triangulation by Lemma~\ref{lem:polygon},
remove the temporary link and restore the compressed arcs.
The reflected passage on the $D,A$ side runs in reverse from
$xbd$ to $pda$. The halves meet along the same two triangles
$pbd,xbd$. This completes the alignment case and the proof.
\end{proof}

\begin{corollary}\label{cor:tri}
Four triangular sectors are flexible.
\end{corollary}
\begin{proof}
The simple quadrilateral $abcd$ has a diagonal splitting it
into two positive triangles, also in the presence of a straight
or reflex corner. If the diagonal contains $x$ use (ii).
Otherwise $x$ lies in one of the triangles, and the diagonal
crosses the spoke to the opposite tip in the other triangle.
The two sectors there form a strictly convex quadrilateral.
This gives (i) for either choice of opposite sectors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:star}]
The first assertion implies the second by taking a single
exterior link. For (3) implying (1), the disjunction
\eqref{eq:turn} gives (i) or (ii) for the choice $B,D$.
In either equality case the opposite sector $A$ is triangular.
Clipping the other choice $A,C$ leaves four triangular sectors,
so Corollary~\ref{cor:tri} and its proof apply.

For necessity suppose the test fails but there is a traversal
from $pbc$ to $pda$. Write $c=v_0,\ldots,v_m=d$ for the
outer chain of $C$, with $m\ge2$. The link at $p$ triangulates
$Q$, possibly using $x$ as well. An ear at an internal chain
vertex gives a cell with two port faces and a third boundary
face in the plane of $C$. It can have at most one dual neighbor
and owns neither required end. Consequently no such ear can
occur. In particular no diagonal of the link can skip part of
the chain by joining two nonconsecutive chain vertices. Indeed
it cuts off a subpolygon of $C$ away from $x$, forcing an ear
at an internal chain vertex.

First let $S_a,S_b\le0$. Failure gives $T_c,T_d\le0$.
Without $x$ the triangulation needs two nonadjacent ears, while
only $a,b$ are available. Thus $x$ occurs. The triangle at $ab$
must have tip $x$. In fact the outer chain of $C$ is in the
closed cone opposite the rays $xa,xb$. This follows for $c,d$
from the two signs and the cyclic order, hence for the chain
from convexity of $C$ at $x$. Any other tip would place $x$
inside the triangle or on an edge. The triangles at $bc,da$
likewise have tip $x$. Neither can use the other corner of
$ab$, and a tip along the chain would require a skipped subchain
or a strict ear at $c$ or $d$. The cell $pxab$ has only the
two prescribed end cells as possible neighbors, since $xab$
and $pab$ are on the boundary. Its forced passage leaves no
place for the cells at the chain.

Otherwise we may reflect and assume $S_a>0$, so $T_a\le0$.
In the simple quadrilateral $abcd$ the corner at $b$ is then
strictly convex, and its turn is unchanged in $Q$. It follows
that $S_b\le0$ and $T_d\le0$. Only $b,c$ are possible ear
tips, so again $x$ occurs. The triangle at $da$ has tip $x$,
since the alternatives $b,v_{m-1}$ require strict ears at
$a,d$, respectively, and all earlier tips on the chain skip
a subchain.

The edge $xa$ is now present. A chain vertex $y$ cannot be
the tip at $ab$, since
\[
                         \det(a-x,y-x)\le0 .
\]
Indeed this holds at $c$ by $S_b\le0$, at $d$ by the cyclic
order, and throughout the sector of $C$ by convexity. At $a$
the triangle using $ab$ must be on the $b$ side of $xa$.
Thus $pxab$ is forced and must use its adjacency to $pxda$,
exhausting the $pda$ endpoint.

Finally the link triangle at $v_{m-1}d$ has tip $x$. A tip $a$
would require a positive turn at $d$. A tip $b$ would use $bd$,
which cannot be drawn. In fact $S_a>0$ puts $a$ in the angle
$dxb$ of size below $\pi$, and $T_a\le0$ puts $a$ on or inside
the triangle $dxb$. For $T_a<0$ the point $d$ lies to the right of the directed
side $ab$. Since $T_b>0$, the segment $bd$ then leaves $Q$
near $b$. For $T_a=0$ it passes through $a$. Every other chain tip skips a
subchain. The cell $pxv_{m-1}d$ now has two boundary faces,
$p v_{m-1}d$ and $x v_{m-1}d$, so it too requires the adjacency
to $pxda$. This contradicts the exhausted endpoint.
\end{proof}

\begin{example}\label{ex:star}
Read $(X,Y,h)$ as the homogeneous point $(X,Y,h,1+h)$, with
affine coordinates obtained by dividing by the fourth entry,
and put $p=(0,0,1,1)$. Take
\[
\begin{array}{c|rrrrrr}
         & a&b&c&z&d&x\\ \hline
 X       & 2&0&-2&-5&-1&0\\
 Y       & 0&2&-1&-5&-2&0\\
 h       & 1&2& 3&10& 3&0
\end{array}
\]
Projection from $p$ is given by $(X,Y)$ up to scale. The facets
missing $p$ are $xab,xbc,xczd,xda,bcz,azd$ by the supporting
plane test. The only coplanar quadruple is $xczd$. We have
$S_a=S_b=T_c=T_d=-1$. Thus no filling of the four sectors at $x$
gives the specified passage. Both requested ports are interior
triangles in the pull of the whole polytope, which has a traversal
by coning, in order, the triangles
\[
             xab,\quad xbc,\quad bcz,\quad czd,\quad
             xcd,\quad xda,\quad azd .
\]
\end{example}

The failing sector can have any prescribed size at least four.
Replace $z$ in its plane $h=-X-Y$ by a nonempty chain with
\[
                 (X,Y)=(-5+t+t^2,-5-t+t^2)
\]
at increasing, sufficiently small rational values of $t$.
The successive turns on the chain are positive by the Vandermonde
determinant, with positive factor $2$. At the two ends the
limiting tangent $(1,-1)$ makes positive turns with the incoming
and outgoing sides, with determinant $7$ in each case. The
remaining strict turns, the failed signs and the strict slacks at
the three triangular facets of the star persist. Thus the plane
of $C$ still exposes precisely the enlarged polygon, all its
corners are extreme, and the same local exclusion applies.

\section{Several degree-four sites on the same facet}\label{sec:shared}

We give a simultaneous version in which the individual regions
can all contain the same polygon. Let $C$ be a true polygonal
facet with at least four corners and let $X$ be a nonempty set
of nonconsecutive corners of $C$ that are interior sites. At each
$x\in X$ use the preceding notation, with $d,x,c$ consecutive
on $C$. Require degree four at $x$ and triangles
$D=xda,A=xab,B=xbc$. Suppose that replacing all arcs $d,x,c$
by $d,a,b,c$ gives a simple boundary, with the indicated union
a disk. In particular there are no additional identifications of
edges of the three-triangle pieces.

\begin{theorem}\label{thm:shared}
Assume that every $x\in X$ passes~\eqref{eq:turn} in its own
star. Use a successful strict test at $a$ or $b$ whenever possible.
At each other site choose a successful test at $c$ or $d$ and
distinguish $xc$ or $xd$, respectively. Suppose either
\begin{enumerate}
\item the distinguished sides have pairwise disjoint endpoints, or
\item all the chosen tests are strict and $C$ together with the
triangles attached at the distinguished sides has strictly convex
projection.
\end{enumerate}
Then the region over the whole disk just described is flexible.
\end{theorem}

The first alternative is automatic if the chosen sites are at
distance at least three along the boundary of $C$. It permits
arbitrarily many exact alignments.

\begin{proof}
\emph{Reduction of the exterior links.}
At a site $x$ count the marks on $da,ab,bc$. For an odd count,
clip off $dxc$ from $C$ and combine it with $D,A,B$. Give this
four-triangle region its old marks and the additional mark on
$dc$. It is flexible by Corollary~\ref{cor:tri}. These cuts do
not cross. If fewer than three corners of $C$ remain, it was a
quadrangle with both opposite sites cut off. Use the common chord
as a selected link directly between the two regions and apply
Lemma~\ref{lem:replace}. Otherwise keep the notation $C$ for the
remaining polygon.

For the even counts the following choices use just the three
outer triangles unless explicitly stated otherwise. We name
a cone cell by its triangle.
\begin{itemize}
\item With no marks, use the path $D,A,B$. This gives an exterior
link on the two sides of $C$ at $x$.
\item If $A$ and one of $B,D$ are marked, join both marks to
$C$, using the marked one of $B,D$ alone on its side and the
other two cells in order on the other side.
\item If $B,D$ are marked and the chosen test is strict at
$a$ or $b$, join both marks to $C$ after a change. For instance
at $b$ traverse $B,A$ from $pbc$ to $pxc$ using the single-tip
construction of Lemma~\ref{lem:reserve}, with $A$ the polygon
and $B$ the attachment. Use $D$ alone from $pda$ to $pxd$.
\item For each remaining piece $B,D$ are marked. Provisionally
join the two marks by the path $D,A,B$.
\end{itemize}

Represent $C$ as one node with the assigned contacts, including
any marked chords, and the odd pieces as separate nodes. Include
the exterior links and the paths just chosen. Every degree is
even. A circuit component away from $C$ has no odd piece, since
each such piece is linked to $C$. Consequently each such component
contains a provisional path. In each break just one provisional
path, using the distinguished side there. If it is $xc$, keep
$D,A$ as one path. Thus $B$ is now attached to $C$ with $pbc$
and $pxb$ paired through the rest of the circuit. Its
\emph{reserve} $dx$ on $C$ has no contact. For $xd$ reflect this
operation. We call the remaining attached triangles the selected
triangles. All reserves are distinct, since the centers were
nonconsecutive.

If the component at $C$ has edges, take an Euler circuit there,
replacing the odd pieces by flexibility first. Removing $C$ from
it leaves an exterior matching on its assigned sides. If $C$
was isolated this matching is empty, but then some selected
triangle exists, since the original mark set was nonempty. With
no selected triangle use Lemma~\ref{lem:polygon}. With just one
use the strict or aligned construction in the proof of
Proposition~\ref{prop:clip}, using its unmarked reserve. In the
aligned case this includes switching the common base in $D,A$
when $B$ is the attachment, or the reflected switch.

\smallskip
\noindent\emph{Several selected triangles.}
The union with $C$ is convex in projection. In case (1) one can
examine the two ends of each selected side separately. For $B$ at
$xc$ the turn at $c$ is strict by $T_c>0$ and can only improve
if the neighboring chain was clipped. At $x$ the angle is at
most $\pi$ by $S_c\ge0$. All tips and all other corners have
strict turns. In case (2) we have only removed ears and clipped
corners from the assumed strictly convex polygon. The cone union
is convex in space by intersection with the cone of directions.
A straight corner $x$ gives the planar quadrangle $pbxd$, with
no further corner on its supporting plane.

First assume disjoint endpoints. If some selected attachment is
strict, choose such a tip for $q$ in the upper row construction.
At another attachment with a straight corner keep the original
diagonal $px$ in its planar quadrangle. The row cells remain
positive since $q$ is off that plane. The construction in
Section~\ref{sec:tips} for a gap with inactive end applies with
the reserve at $q$. Compressions can only make the other straight
corners strict or leave them unchanged.

If all are aligned, choose an apex $q=b$ and switch the common
base $pbxd$ on both sides at that site. As in
Proposition~\ref{prop:clip}, this puts the contact $xbd$ directly
on the lower copy of $C$ and removes the row cell on $dx$.
Keep the old diagonals at the other alignments when they remain
straight. If some reserve belongs to a gap of length at least two,
choose its tip for $q$. Begin the row on the other side of $q$
and take right connections at all other tips. Every gap, including
the shortened last gap, is nonempty and takes one connection.
Use the one-connection rule from Section~\ref{sec:tips}. The
direct terminal at $q$ prevents a premature circuit.

Otherwise each reserve is alone in its gap. There are as many
distinct reserves as gaps, so all gaps are unmarked singletons.
Again begin the row on the side of $q$ away from its reserve.
Take left connections at all other tips. The first gap has two
connections and joins them. Every subsequent nonempty gap has one,
and no connection is needed in the missing last gap. As before,
the lower polygon closes the paths.

\smallskip
\noindent\emph{Attachments sharing an endpoint.}
It remains to treat case (2) when some attachments are consecutive.
There cannot be three in succession, since each has a reserve on
one side. Group each consecutive pair into one unit. Choose $q$
in such a unit. Within each unit require both inward connections.
The two meet directly on the face at their common endpoint. For
the unit containing $q$ one is the corresponding end contact at
$q$. It thus leads to a terminal through the other tip. In each
other unit the two tip paths together give a path with two terminals.

Follow the interval from the unit of $q$ on the side of its
reserve to the next unit, possibly the same unit. Direct each
intermediate single attachment to take its connection away from
$q$ along the interval. Each gap takes one connection, counting
the one supplied by $q$. In any other interval between units
neither end supplies a connection. Both bounding attachments
have their reserves facing into that interval. Some gap therefore
has reserves pointing into it from both sides, by following the
sequence of reserve directions. Direct each single attachment
away from this gap. The gap takes no connection and all the other
gaps in the interval take one each.

For such a gap with no connection but with marks, compress to one
side per mark and give each a terminal. With no marks it has at
least two distinct reserve sides. Traverse its whole row between
two terminals. Each of the one-connection gaps is handled as
before. All paths at attachments lead to terminals, including
the one through $q$. Thus the lower copy can close all paths
by Lemma~\ref{lem:polygon}. The operations preserve every
external port of the original region.
\end{proof}

\subsection{Extending a partial coloring}
We state explicitly how these local assertions give traversals
of the whole polytope. Degrees in the following criterion refer
to the graph of true polytope edges.

\begin{corollary}\label{cor:colour}
Precolor the rim and some interior sites of the projected disk
red and blue, including all interior sites of degree at least five.
Assume one of the following.
\begin{enumerate}
\item The rim has two changes of color and the monochromatic
edges on the colored sites form a forest.
\item The rim is monochromatic and is the only monochromatic
cycle on the colored sites.
\end{enumerate}
In each component induced by the uncolored sites containing
no site of true degree three, choose one site. Suppose the \emph{whole, untruncated} stars of the chosen
sites can be grouped into regions from
Proposition~\ref{prop:clip} or Theorem~\ref{thm:shared},
including individual four-triangle stars, with disjoint sets
of true faces. In case (2) assume some interior site survives
deletion of the chosen sites. Then $P$ has a mesh admitting,
respectively, a traversal between the ports at the two rim
changes or a spanning dual cycle.
\end{corollary}
\begin{proof}
Replace each group by a single combinatorial face. Since all
faces are taken whole, this deletes only the chosen sites and
their spokes and introduces no new diagonals. The remaining uncolored
graph has in each component a vertex of degree at most three in
the current \emph{disk}. This is either an original site of degree
three or a neighbor of a deleted site. Root a spanning tree of
the component there. Color the vertices in decreasing depth so
that each has at most one earlier neighbor of its own color. This
is possible since each has at most three colored neighbors at its
turn. No new monochromatic cycle appears.

Every remaining face has a mixed side, since a monochromatic
facial cycle could only be the whole rim, excluded in case (2)
by the surviving interior site. In the full plane dual including
the exterior, keep just the edges across mixed sides. All degrees
are even. Its components correspond to the complementary regions
of the monochromatic graph, since exactly the mixed edges can be
crossed in passing between face interiors. There is one region
for a forest and two when the only cycle is the rim. In the latter
case the exterior node is isolated. Thus the positive-degree
part is connected. Apply Lemma~\ref{lem:replace} to its Euler
circuit, using Lemma~\ref{lem:polygon} on ordinary faces. In
case (1) the exterior node simply joins the two changes and
deleting its visit gives the required traversal. In case (2)
the circuit is already internal.
\end{proof}

For example, on a chordless rim, color the rim blue and all
interior sites of degree at least five red. It suffices for
the precoloring in (2) that the latter sites induce a forest.
For two prescribed adjacent rim ports one can instead give
their common rim vertex the red color also, provided the rim
is chordless and \emph{all} interior sites of degree at least
five form an independent set. The conditions on the uncolored
components must still be checked.

\section{An unbounded family with exact losses}\label{sec:examples}

\begin{theorem}\label{thm:family}
For every $k\ge3$ there is a rational convex three-polytope
on $10k+1$ vertices with one $3k$-gonal facet and all other
facets triangular, and a mesh of $13k-2$ cells satisfying
\[
              \lambda_{\rm p}=3(k-2),\qquad
              \lambda_{\rm c}=4k-2 .
\]
At the specified apex $p$, every pulling mesh has dual path
cover number at least $\lceil k/2\rceil$.
\end{theorem}

\begin{proof}
Use the homogeneous convention of Example~\ref{ex:star} and
the same $p$. For $0\le i<k$ put $\ell=6i$. Take the ten
columns below, transformed by
\[
       (X,Y,h)\longmapsto
        (X+8\ell,\;Y-2\ell X-8\ell^2,\;h).
\]
The parameter $J$ is $3$ for the theorem. We verify the
realization also for $J=4$, independently in each block.
\[
\begin{array}{c|rrrrrrrrrr}
     &d&x&c&a&b&r_1&r_2&r_3&r_4&r_5\\ \hline
 X   &8&0&-8&4&-4&6&3&0&-3&-6\\
 Y   &-8&0&-8&J&J&0&7&10&7&0\\
 h   &0&0&0&1&1&4&4&4&4&4
\end{array}
\]

The polygon $C$ at height zero consists of the sites $d,x,c$
in decreasing block order. They lie on $Y=-X^2/8$.
The rim follows $d,r_1,\ldots,r_5,c$ in each block.
Indeed the successive slopes in order of increasing $X$ are
$4,7/3,1,-1,-7/3,-4$ within a block, less $2\ell$.
The slope between this block and the next is $-2\ell-6$.
The resulting upper chain is strictly concave and its closing
chord lies strictly below the intermediate sites. In each block
$x,a,b$ are interior to the polygon bounded by that block's rim
arc and $cd$.

The far triangles in one block are
\[
\begin{array}{lll}
 D=xda,& A=xab,& B=xbc,\\
 U_1=dar_1,& U_2=ar_1r_2,& U_3=ar_2r_3,\\
 U_4=abr_3,& U_5=br_3r_4,& U_6=br_4r_5,\\
 U_7=bcr_5.&&
\end{array}
\]
For a check, in the unshifted coordinates the support inequalities
are $Eh\ge \alpha X+\beta Y+\gamma$, with the following rows
$(\alpha,\beta,\gamma,E)$. Reflect in $X$ for the other triangles.
\[
\begin{array}{c@{\qquad}rr}
\toprule
     & J=3 & J=4\\ \midrule
  D   &(1,1,0,7)&(1,1,0,8)\\
  A   &(0,1,0,3)&(0,1,0,4)\\
  U_1 &(18,7,-88,5)&(20,7,-104,4)\\
  U_2 &(21,9,-106,5)&(21,9,-118,2)\\
  U_3 &(1,1,-6,1)&(3,3,-22,2)\\
  U_4 &(0,3,-2,7)&(0,1,-2,2)\\
\bottomrule
\end{array}
\]
Substitution gives equality at exactly the indicated local
vertices and strict inequality at $p$. At absolute shift
$t\ge6$ the other blocks satisfy
\[
 |X|\le8+8t,\qquad Y\le10+16t-8t^2,\qquad
 Y+3|X|\le34+40t-8t^2<0 .
\]
This suffices for every row of the table. These supported
triangles and $C$ tile the projected disk. The lateral faces
are the triangles on the rim sides, and every listed site is
extreme.

Use the cone at $p$. In each $L_i$ its ten cells form the
cycle
\[
                  D,U_1,\ldots,U_7,B,A
\]
with just one additional edge, $AU_4$. A spanning path from $D$
to $B$ would have to use both chains through $U_4$ because the
six cells $U_1,U_2,U_3,U_5,U_6,U_7$ have degree two. This
leaves no place for $A$. Hence all costs are one. In any path
cover of a pulling mesh at $p$, each $L_i$ must contain an
endpoint. Otherwise its ten cells would have to be covered by
a single interval between the only two interfaces, which is
impossible. This argument is independent of the triangulation
of $C$.

At $J=3$ the ear $xbc$ attaches strictly to $C$. The turn at
$c$ is strict since $c$ is on the rim and $b$ is interior. At
$x$ we have $\det(b-x,d-x)=8$ in the projection. The attachment
edges are disjoint. Thus Theorem~\ref{loss} applies with $m=2k$.
Triangulate $H$ in path order between two distinguished sides
as in Lemma~\ref{lem:polygon}. There are $2k-2$ triangle nodes,
all on that path. None is a leaf of the augmented tree because
every ear of $H$ has a distinguished side. There are $k$ added
leaves and therefore $k-2$ nodes of degree three. The remaining
$k$ triangle nodes have weight one. Hence $W=k+4$, while
$A=4k-2$. Counting also the ten cells of each $L_i$ gives
$13k-2$ old cells, as asserted.
\end{proof}

At $J=4$ both $b,x,d$ and $a,x,c$ are collinear in projection.
The weak inequalities in~\eqref{eq:turn} apply. With an arbitrary
mix of the two values of $J$, color the rim blue and each $a,b$
red. The red sites induce a matching. The only other interior
sites are the centers $x$, all on $C$. Their distinguished
edges $xc$ are disjoint. Theorem~\ref{thm:shared} and
Corollary~\ref{cor:colour} therefore give a spanning cycle
even with every block aligned. We do not claim the same optimum
under these alignments.

\section{Verification and limitations}\label{sec:scope}

The proofs above are independent of the numerical checks.
The accompanying files~\cite{data} record the coordinates and
the cell orders. We verified the supporting planes, exact volumes,
incidence signs, intersections and dual adjacencies over the
rationals. For the intersection test, disjoint vertex sets with intersecting hulls give
a signed dependence by subtracting two convex combinations.
One of least support with these signs is a circuit. Indeed any
dependence on a proper subset could be added in a suitable
multiple until a coefficient first vanishes. On extreme points of a three-polytope this requires
four or five points. Thus signed minors suffice, including for
internal coplanar quadrilaterals.

\begin{table}[ht]
\caption{Full meshes in the family. Each entry $N\,(r)$ gives
the total size of the resulting mesh and the loss of old cells. The first four rows attain both minima.
Dashes indicate cases checked only for cycles.}
\label{tab:checks}
\centering
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Parameters & Vertices & Old cells & $W$ & Path & Cycle\\
\midrule
$3,3,3$              &31 &37  &7  & $39\,(3)$   & $46\,(10)$\\
Five $3$'s          &51 &63  &7  & $69\,(11)$  & $80\,(18)$\\
Eight $3$'s         &81 &102 &7  & $116\,(23)$ & $131\,(30)$\\
Eleven $3$'s        &111&141 &15 & $159\,(27)$ & $182\,(42)$\\
Six $4$'s           &61 &76  &-- & --           & $96\,(24)$\\
$4,4,3,4,3,4,4$     &71 &89  &-- & --           & $114\,(26)$\\
\bottomrule
\end{tabular}
\end{table}

The two middle strict examples of Table~\ref{tab:checks} use
branching triangulations of $H$. In each case we recomputed
the weighted diameter independently of the construction.
For three attachments on a nonagon we checked all $3^3$ choices
of the paired faces and all four choices of an even set of three
available free contacts. All $108$ requests succeeded.

For Example~\ref{ex:star}, retaining the two exterior cells over
$bcz,azd$ allows seven fillings. Of the $25$ nonempty even
selections with a matching on the five ports, two fail. They
are the return between $pbc,pda$ alone and that return with an
additional one between $pcz,pzd$. For the second exception of
Theorem~\ref{thm:tips} take $s,t,u,v$ in order at
$(-2,-2),(2,-2),(2,2),(-2,2)$ at height zero and put the tips
at $(0,-3,3),(0,3,3)$ in the coordinates of
Example~\ref{ex:star}. All $18$ fillings fail with the stated
returns. Raising the first tip height to $4$ gives $26$ fillings,
two successful. The enumeration starts with each triangulation
of the quadrilateral, completing open triangular faces in turn
with every compatible nonflat tetrahedron on the available
vertices. No other facet requires a choice.

\subsection*{Formal scope}
Lean~4 verifies the real height comparisons in Section~\ref{sec:tips}
and the separation of path ends by a retained full triangular
section in a geometric mesh. From the integer homogeneous rows
it also excludes both failed requests of Example~\ref{ex:star}
and the six-contact request at equal heights in a signed incidence
model.

Here is the written reduction to that model. Record the cells
present and the faces selected by the circuit. Each fixed wall
has an inward owner. An internal face of a cell needs an opposite
owner, since owners on the same side would overlap. Determinant
signs detect the sides. On supports and ports exactly the marks
are selected. Each triple of faces of a cell contains one or two
selections, since the cell uses two faces. A block spending both
incidences of every cell on faces and returns within it cannot
leave another required return outside. The formal checks use
these necessary conditions. The assembly and full loss formula
remain written proofs.

\subsection*{Limits}
The loss formula needs the stated geometry and contact data.
The local exclusions require fixed ports. Corollary~\ref{cor:colour}
leaves open the case of arbitrary dense graphs on high-degree
sites. The unrestricted Problem~29 remains unresolved here.

\subsection*{Contributions}
Nazeeh Abdul-Hadi selected the problem, specified the geometric
constraints and directed the work on contact data and verification.
OpenAI Codex developed the proofs, examples, software and manuscript.
Independent Codex readings provided internal checks.

\end{document}